\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,longtable,array}
\usepackage[skip=6pt]{caption}
\usepackage{placeins}
\usepackage[hyphens]{url}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newcommand{\W}{W}
\newcommand{\Wopt}{W^{*}}

\title{Worst-Case-Optimal Shellsort Gap Sequences for up to 47 Elements, and Best-Found Sequences for up to 512}
\author{Michael Dokken\\ \small Independent researcher\\ \small \texttt{mkdokken@gmail.com}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study the gap sequences that minimize the worst-case number of comparisons of Shellsort on $N$ distinct keys. Exact optima were previously established for $N \le 16$ by Lee (2021). We determine the optimum, and every sequence attaining it, for all $N \le 47$ by exhaustive search. Two ideas make this feasible. The worst case of one sequence is computed by a dynamic program whose state space is reduced by treating the first pass, and passes with gaps of at least $N/2$, separately. And the $2^{N-2}$ sequences are not examined one by one: a single sufficiently costly input in which no inversion spans more than $p$ positions can eliminate every sequence that shares a given set of gaps up to $p$. At $N = 47$ this replaces $3.5 \cdot 10^{13}$ sequences by $6.7 \cdot 10^{6}$ nodes of a search tree. For $16 \le N \le 37$ the optimal sequences are almost all built on 1, 4, 7, 9; for $38 \le N \le 47$ some are built on 1, 4, 7, 9 and some on 1, 4, 9, 11. For seven sizes from $N = 64$ to $N = 512$, where exact computation is out of reach, we give the best sequences found by a heuristic search together with lower bounds on their worst case; these sequences are not claimed to be optimal. They begin 1, 4, 9, 11, 30 from $N = 91$ on.
\end{abstract}

\section{Introduction}\label{sec:intro}

Shellsort \cite{shell} sorts an array by a series of insertion-sort passes over elements a fixed distance, the \emph{gap}, apart, with the gaps decreasing to 1. Its performance depends on the gap sequence. For the worst case, the best bound known is $\Theta(N \log^2 N)$, attained by Pratt's sequence \cite{pratt}, and no sequence does better than $\Omega(N (\log N / \log\log N)^2)$ \cite{pps,poonen}; whether the gap between the two can be closed is open. In addition, Pratt's sequence is not practical: it has so many gaps that even a sorted array costs on the order of $N \log^2 N$ comparisons. This paper therefore asks directly which gaps minimize the worst case for an array of a given size.

For the average case, the best gaps for a given size have been sought by computer search, most notably by Ciura \cite{ciura}; a companion paper \cite{avgpaper} continues his work to large arrays. For the worst case much less is known. Lee \cite{lee16} established the sequences that minimize the worst-case number of comparisons for $N \le 16$ by a minimax search, and listed the best sequences known for $17 \le N \le 30$ without proof of optimality. The difficulty is twofold: the worst case of a single sequence is a maximum over $N!$ inputs, and there are $2^{N-2}$ sequences.

This paper contributes:

\begin{enumerate}
\item a method that finds the optimal worst case, and all sequences attaining it, by exhaustive search through $N = 47$ (Sections \ref{sec:one} and \ref{sec:search});
\item the resulting table of optimal sequences for $6 \le N \le 47$ (Section \ref{sec:exact}); the values are below Lee's published upper bounds at every size from 17 to 30;
\item best-found sequences for $N = 64, 91, 128, 181, 256, 362, 512$, with lower bounds on their worst case (Section \ref{sec:large}).
\end{enumerate}

The results for $N \le 47$ are exact, subject to the correctness of the programs (Section \ref{sec:trust}). Those for $N \ge 64$ are experimental. We publish them because good beginnings of a sequence at one size tend to remain good at larger sizes, so they indicate what worst-case-optimal sequences for larger arrays may look like.

\section{Preliminaries}\label{sec:prelim}

A \emph{gap sequence} for $N$ elements is a set $G$ of integers with $1 \in G \subseteq \{1, \dots, N-1\}$; we write it in increasing order. Shellsort makes one pass for each gap, from the largest down to 1. The pass for gap $h$ sorts by straight insertion each of the $h$ \emph{chains} of elements $h$ positions apart:

\begin{verbatim}
    for i = h, ..., N-1:
        t = a[i];  j = i
        while j >= h and a[j-h] > t:
            a[j] = a[j-h];  j = j - h
        a[j] = t
\end{verbatim}

Every evaluation of \texttt{a[j-h] > t} counts as one comparison. Thus an element that is preceded in its chain by $t$ elements, $a$ of them smaller, costs
\begin{equation}\label{eq:cost}
t - a + [a > 0]
\end{equation}
comparisons when it is inserted: one for each larger element it passes, and one more if a smaller element stops it. In particular a pass with gap $h$ costs at least $N - h$ comparisons, and exactly $N - h$ if every chain is already sorted.

Let $\mathrm{cost}_G(x)$ be the number of comparisons on input $x$, a permutation of $0, \dots, N-1$. We write $\W(G) = \max_x \mathrm{cost}_G(x)$ for the worst case of $G$, and $\Wopt(N) = \min_G \W(G)$. A sequence is \emph{optimal} if $\W(G) = \Wopt(N)$. For $N \le 4$ the only optimal sequence is $\{1\}$, and for $N = 5$ the optimal sequences are $\{1\}$, $\{1,3\}$ and $\{1,3,4\}$, with $\Wopt(5) = 10$; the tables start at $N = 6$. When several sequences are optimal we list first the one with the lowest average number of comparisons on random permutations.

\section{The worst case of one sequence}\label{sec:one}

\subsection{The worst input as a heaviest path}\label{sec:path}

\begin{lemma}\label{lem:path}
Let $x$ be an input in which value $v$ is at position $p$, and let $S$ be the set of positions holding values smaller than $v$. The number of comparisons made in all passes while $v$ is the element being inserted depends only on $S$ and $p$.
\end{lemma}

\begin{proof}
Replace every value smaller than $v$ by 0 and every larger value by 2, and $v$ by 1. A pass sorts each chain, and sorting a chain of these symbols puts its 0s first and its 2s last. Hence the pattern of symbols before each pass is determined by the pattern before the previous one, and so by $S$ and $p$. When $v$ is inserted in some pass, the elements before it in its chain are the ones that preceded it in that chain at the start of the pass. Their number $t$ and the number $a$ of 0s among them can be read from the pattern, and the cost is given by (\ref{eq:cost}).
\end{proof}

Write $c(S, p)$ for this cost. An input corresponds to a sequence of sets $\emptyset = S_0 \subset S_1 \subset \dots \subset S_N$, where $S_v$ is the set of positions of the values below $v$, and
\[ \mathrm{cost}_G(x) = \sum_{v=0}^{N-1} c(S_v,\, S_{v+1} \setminus S_v). \]
So $\W(G)$ is the weight of a heaviest path from $\emptyset$ to $\{0, \dots, N-1\}$ in the lattice of subsets of positions, and can be computed by dynamic programming over $2^N$ states. This is sufficient up to $N$ in the low twenties.

\subsection{The first pass}\label{sec:first}

\begin{lemma}\label{lem:first}
Let $h_1$ be the largest gap of $G$, let $m_1, \dots, m_{h_1}$ be the lengths of its chains, and let $G' = G \setminus \{h_1\}$. Then
\[ \W(G) = \sum_{r} \binom{m_r}{2} + \max_{y}\ \mathrm{cost}_{G'}(y), \]
where the maximum is over all arrays $y$ whose $h_1$-chains are sorted.
\end{lemma}

\begin{proof}
By (\ref{eq:cost}) the first pass costs at most $\binom{m}{2}$ on a chain of $m$ elements, and its output is $h_1$-sorted; this gives $\le$. Conversely, for any $h_1$-sorted $y$, the input obtained by reversing each $h_1$-chain of $y$ makes the first pass cost exactly $\sum \binom{m_r}{2}$ and produce $y$.
\end{proof}

This reduction is the basis of Lee's search \cite{lee16}. Combined with Lemma \ref{lem:path} it shrinks the state space: when the values are placed in increasing order into an $h_1$-sorted array, each chain is filled from its start, so a state is the number of values placed in each chain, and there are $\prod_r (m_r + 1)$ states. For $\{1, 4, 9, 11, 21\}$ at $N = 46$ this is $4^4 \cdot 3^{17} = 3.3 \cdot 10^{10}$ states instead of $2^{46} = 7.0 \cdot 10^{13}$.

\subsection{Pair passes}\label{sec:pair}

A gap $h \ge N/2$ has chains of at most two elements. We call its pass a \emph{pair pass}. It consists of $N - h$ compare-exchanges, costs exactly $N - h$ on every input, and its possible outputs are exactly the arrays $y$ with $y[i] < y[i + h]$ for all $i$. Many optimal sequences contain such gaps, and Lemma \ref{lem:first} is of little use for them: with $h_1 = 45$ at $N = 46$, the product $\prod (m_r + 1)$ is $3 \cdot 2^{44}$.

Instead, the leading pair passes contribute their constant cost, and the first pass that is not a pair pass, with gap $\ell$, is treated as in Lemma \ref{lem:first}, except that the maximum is now over the arrays that the pair passes can output (Lemma \ref{lem:pairs} in the Appendix). The dynamic program places the values in increasing order into the input of the $\ell$-pass, charges the cost of that pass as each value is placed, and records which positions involved in a constraint $y[i] < y[i+h]$ are filled. Positions not involved in any constraint may be filled from the back of each $\ell$-chain without loss (Lemma \ref{lem:backfill}), which keeps the additional state small. For a further class of sequences, in which every pair joins the first position of one $\ell$-chain to the last position of another, the constraints reduce to rules on the order in which the chains receive their values, and no additional state is needed (Lemma \ref{lem:rules}). The statements and proofs are in the Appendix.

\subsection{Memory}\label{sec:mem}

Each transition places one value, so the dynamic program proceeds by levels and only two consecutive levels are kept. At a level with $L$ values placed, each of the remaining values costs at least one comparison in every pass unless it becomes the head of a chain, which gives a lower bound on the remaining cost; the difference between the true remaining cost and this bound fits in one byte per state. The levels can be written to disk, to reconstruct an input that attains the maximum or to save memory. The cost grows quickly with $N$. A single sequence needed up to 8.6 GB of memory at $N = 45$, and up to 48 GB and several hours at $N = 46$ and 47. The largest one solved, $\{1, 4, 7, 9, 26, 46\}$ at $N = 47$, has $3.0 \cdot 10^{10}$ states in its largest level and took 6 hours with 46 GB.

\section{Searching over all sequences}\label{sec:search}

\subsection{Eliminating families}\label{sec:family}

Call an input \emph{$p$-local} if $x[i] < x[j]$ whenever $j - i > p$, that is, if no inversion spans more than $p$ positions. For a sequence $P$ with largest gap $p$, let the \emph{family} $F(P)$ be the set of all sequences $P \cup Q$ in which every gap of $Q$ exceeds $p$. It has $2^{N-1-p}$ members.

\begin{lemma}\label{lem:family}
If $x$ is $p$-local, then for every $G = P \cup Q$ in $F(P)$,
\[ \mathrm{cost}_G(x) = \mathrm{cost}_P(x) + \sum_{h \in Q} (N - h). \]
\end{lemma}

\begin{proof}
The passes for the gaps of $Q$ come first. In a pass with gap $h > p$, consecutive elements of a chain are more than $p$ positions apart and therefore in order. Every chain is already sorted, so the pass makes $N - h$ comparisons and moves nothing. The passes of $P$ then run on $x$ itself.
\end{proof}

Hence if $\mathrm{cost}_P(x) > T$ for a $p$-local input $x$ and some $T \ge \Wopt(N)$, no member of $F(P)$ is optimal: one input and one simulation eliminate $2^{N-1-p}$ sequences.

For example, at $N = 10$ we have $\Wopt = 35$, attained by $\{1, 6, 9\}$. The input
\[ (0, 1, 3, 2, 6, 8, 9, 4, 5, 7) \]
is 4-local and costs 39 comparisons with $\{1, 2, 3, 4\}$. This eliminates all 32 sequences whose gaps up to 4 are exactly 1, 2, 3, 4.

\subsection{The search}\label{sec:tree}

The search walks the tree whose root is $\{1\}$ and in which the children of $P$ are the sequences $P \cup \{g\}$ with $g$ larger than every gap of $P$. Throughout, $T$ is a threshold: it starts at a trial value and is lowered to $\W(G)$ whenever the method of Section \ref{sec:one} gives an exact value $\W(G) < T$. At a node $P$ with largest gap $p$:

\begin{enumerate}
\item if a $p$-local input $x$ with $\mathrm{cost}_P(x) > T$ is found, the family $F(P)$ is eliminated and the subtree is skipped;
\item otherwise the sequence $P$ itself is examined: it is eliminated if any input costs more than $T$; failing that, $\W(P)$ is computed exactly, or, if that computation is too large, $P$ is recorded as an open candidate. Then the children are visited.
\end{enumerate}

By Lemma \ref{lem:family}, a $p$-local input for $P$ is also $g$-local for a child $P \cup \{g\}$ and costs $N - g$ more there, so a child with a small new gap is often eliminated by the input of its parent. All eliminating inputs are also kept and tried first at later nodes. New inputs are sought by hill climbing and simulated annealing.

\begin{proposition}\label{prop:correct}
Suppose that when the search ends, the worst case of some sequence $G_0$ is known exactly with $\W(G_0) \le T$, and that for every other open candidate an input costing at least $\W(G_0)$ is known. Then $\Wopt(N) = \W(G_0)$, and every optimal sequence is among those not eliminated. If every open candidate either has its worst case computed exactly or has a known input costing more than $\W(G_0)$, the optimal sequences are exactly those whose computed worst case equals $\W(G_0)$.
\end{proposition}

\begin{proof}
$T$ never increases. So every sequence that was eliminated, alone or with its family, has an input costing more than the final $T \ge \W(G_0)$, and is not optimal. Every sequence whose worst case was computed exactly during the search has $\W(G) \ge T$, since otherwise $T$ would have been lowered, and every other open candidate has $\W(G) \ge \W(G_0)$ by assumption. Hence $\W(G) \ge \W(G_0)$ for all $G$.
\end{proof}

The sequence $G_0$ may be one found during the search, in which case $\W(G_0) = T$, or an open candidate whose worst case was computed afterwards. If the trial value was below $\Wopt(N)$, no such $G_0$ exists and the search is repeated with a larger one. The heuristics that look for inputs thus affect only the running time: a missed elimination leads to more nodes and more exact computations, not to a wrong answer. Table \ref{tab:stats} shows how few nodes are visited.

\begin{table}[!ht]
\centering
\caption{The search at selected sizes: number of sequences, tree nodes visited, families eliminated whole, single sequences eliminated by an input, and time for the final pass over the tree on 24 threads (16 threads for $N = 47$). The exact computations for the largest surviving sequences are not included in the times.}\label{tab:stats}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$N$ & Sequences $2^{N-2}$ & Nodes & Families & Single & Time \\
\midrule
17 & 32\,768 & 1\,259 & 1\,044 & 164 & $< 0.1$ s \\
23 & 2\,097\,152 & 8\,344 & 7\,412 & 846 & 0.5 s \\
30 & $2.7 \cdot 10^{8}$ & 64\,927 & 58\,067 & 6\,381 & 170 s \\
35 & $8.6 \cdot 10^{9}$ & 186\,022 & 164\,633 & 21\,368 & 19 s \\
40 & $2.7 \cdot 10^{11}$ & 829\,261 & 706\,207 & 123\,047 & 294 s \\
45 & $8.8 \cdot 10^{12}$ & 2\,915\,067 & 2\,469\,804 & 445\,248 & 1\,046 s \\
47 & $3.5 \cdot 10^{13}$ & 6\,669\,654 & 5\,564\,045 & 1\,105\,580 & 3\,504 s \\
\bottomrule
\end{tabular}
\end{table}

The whole computation for one size, including the exact worst cases of the surviving sequences, took seconds to minutes for $N \le 35$, 1.6 hours for $N = 45$, 12 hours for $N = 46$ and 7 hours for $N = 47$. Up to $N = 45$ it ran on a 12-core laptop with 31 GB of memory; the largest exact computations for $N = 46$ and 47 needed up to 48 GB and ran on an 8-core machine with 64 GB.

\subsection{What is trusted}\label{sec:trust}

The results rest on the correctness of the programs, which are not formally verified. They were checked as follows. The dynamic program agrees with brute force over all $N!$ inputs on 115 random sequences with $N \le 12$, and its three variants agree with each other on several hundred random sequences of larger sizes. For every optimal sequence an input attaining $\Wopt(N)$ is stored, and all stored inputs were re-simulated by a separate, simple program. The inputs that eliminate sequences during the search are not stored; to re-check those eliminations the search must be run again. The inputs for the open candidates at $N = 47$ are stored and can be checked independently. The code and data are available at \cite{repo}.

After these results were posted, the values of $\Wopt(N)$ and the complete lists of optimal sequences for $17 \le N \le 23$ were confirmed independently by a certificate-based computation whose underlying theorem is machine-checked \cite{kazeshima}.

\FloatBarrier
\section{Optimal sequences for $N \le 47$}\label{sec:exact}

Table \ref{tab:exact} gives $\Wopt(N)$ and an optimal sequence for $6 \le N \le 47$. For $N \le 16$ the values agree with Lee's \cite{lee16}. For $17 \le N \le 30$ Lee lists best-known upper bounds of 87, 98, 105, 117, 126 for $N = 17, \dots, 21$ and of 157 to 275 for $N = 22, \dots, 30$; the optimal values are lower at every size. Table \ref{tab:ties} lists the other optimal sequences.

\begin{table}[!ht]
\centering
\caption{Optimal worst-case number of comparisons $\Wopt(N)$, the optimal sequence with the lowest average, its average number of comparisons, and the number of optimal sequences.}\label{tab:exact}
\small
\begin{tabular}{@{}r l r r r@{\hskip 3em}r l r r r@{}}
\toprule
$N$ & Sequence & $\Wopt$ & Average & \# & $N$ & Sequence & $\Wopt$ & Average & \# \\
\midrule
6 & 1, 4 & 14 & 10.633 & 3 & 27 & 1, 4, 7, 9, 26 & 177 & 131.24 & 1 \\
7 & 1, 4, 6 & 18 & 14.390 & 1 & 28 & 1, 4, 7, 9 & 187 & 137.882 & 2 \\
8 & 1, 5, 7 & 23 & 17.765 & 1 & 29 & 1, 4, 7, 9 & 198 & 144.998 & 2 \\
9 & 1, 5, 8 & 29 & 21.445 & 5 & 30 & 1, 4, 7, 9, 29 & 207 & 152.35 & 1 \\
10 & 1, 6, 9 & 35 & 25.512 & 3 & 31 & 1, 4, 7, 9 & 220 & 159.429 & 1 \\
11 & 1, 6, 9, 10 & 41 & 30.682 & 2 & 32 & 1, 4, 7, 9 & 229 & 166.706 & 1 \\
12 & 1, 7, 10, 11 & 48 & 35.432 & 2 & 33 & 1, 4, 7, 9, 32 & 240 & 174.10 & 2 \\
13 & 1, 6, 10 & 56 & 39.546 & 12 & 34 & 1, 4, 7, 9, 33 & 251 & 181.58 & 1 \\
14 & 1, 7, 11, 13 & 64 & 44.896 & 23 & 35 & 1, 4, 7, 9, 33 & 262 & 189.12 & 2 \\
15 & 1, 4, 9, 14 & 71 & 50.581 & 9 & 36 & 1, 4, 7, 9, 19, 34 & 275 & 203.06 & 1 \\
16 & 1, 4, 7, 9 & 78 & 60.611 & 1 & 37 & 1, 4, 7, 9, 35 & 286 & 204.36 & 2 \\
17 & 1, 4, 6, 9 & 86 & 66.574 & 1 & 38 & 1, 4, 9, 11, 21, 35 & 298 & 215.42 & 2 \\
18 & 1, 4, 6, 9, 17 & 94 & 72.924 & 1 & 39 & 1, 4, 9, 11, 21, 38 & 310 & 221.76 & 1 \\
19 & 1, 4, 7, 9 & 103 & 78.220 & 1 & 40 & 1, 4, 7, 9, 28 & 321 & 229.17 & 1 \\
20 & 1, 5, 7, 11 & 112 & 83.511 & 1 & 41 & 1, 4, 7, 9, 28, 40 & 334 & 237.53 & 3 \\
21 & 1, 4, 7, 9 & 121 & 90.863 & 2 & 42 & 1, 4, 9, 11 & 345 & 237.69 & 3 \\
22 & 1, 3, 5 & 131 & 94.507 & 5 & 43 & 1, 4, 9, 11, 21, 41 & 356 & 254.53 & 2 \\
23 & 1, 4, 7, 9 & 139 & 103.933 & 2 & 44 & 1, 4, 9, 11, 21 & 368 & 261.65 & 2 \\
24 & 1, 4, 7, 9 & 148 & 110.625 & 1 & 45 & 1, 4, 9, 11, 21 & 380 & 269.68 & 2 \\
25 & 1, 4, 7, 9, 24 & 158 & 117.657 & 1 & 46 & 1, 4, 9, 11, 21 & 394 & 277.86 & 7 \\
26 & 1, 4, 7, 9 & 167 & 124.178 & 1 & 47 & 1, 4, 7, 9, 26, 46 & 405 & 286.40 & 1 \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[!ht]
\centering
\caption{The optimal sequences other than the one in Table \ref{tab:exact}, for the sizes that have any.}\label{tab:ties}
\small
\begin{tabular}{@{}r >{\raggedright\arraybackslash}p{14.3cm}@{}}
\toprule
$N$ & Other optimal sequences \\
\midrule
6 & \{1,3,5\}, \{1,4,5\} \\
9 & \{1,3,4\}, \{1,4,7\}, \{1,6,8\}, \{1,5,7,8\} \\
10 & \{1,5,8,9\}, \{1,6,8,9\} \\
11 & \{1,4,5\} \\
12 & \{1,3,7,11\} \\
13 & \{1,2,5\}, \{1,3,4\}, \{1,5,6\}, \{1,5,7\}, \{1,5,7,9\}, \{1,5,7,11\}, \{1,6,9,11\}, \{1,6,10,11\}, \{1,7,10,12\}, \{1,7,11,12\}, \{1,8,11,12\} \\
14 & \{1,3,4\}, \{1,3,5\}, \{1,2,5,13\}, \{1,3,7,8\}, \{1,3,7,11\}, \{1,4,5,7\}, \{1,4,5,11\}, \{1,4,7,9\}, \{1,4,9,11\}, \{1,5,6,8\}, \{1,5,6,13\}, \{1,5,7,11\}, \{1,5,8,12\}, \{1,6,7,10\}, \{1,6,10,13\}, \{1,8,11,13\}, \{1,8,12,13\}, \{1,4,5,7,12\}, \{1,4,5,7,13\}, \{1,4,7,9,13\}, \{1,5,7,11,13\}, \{1,6,9,11,13\} \\
15 & \{1,3,7\}, \{1,3,7,8\}, \{1,4,5,7\}, \{1,4,7,9\}, \{1,5,6,8\}, \{1,5,7,13\}, \{1,5,8,14\}, \{1,5,6,8,14\} \\
21 & \{1,4,7,9,20\} \\
22 & \{1,3,7,8\}, \{1,4,5,7\}, \{1,4,7,9\}, \{1,3,7,8,21\} \\
23 & \{1,4,7,9,22\} \\
28 & \{1,4,7,9,26\} \\
29 & \{1,4,7,9,28\} \\
33 & \{1,4,7,9\} \\
35 & \{1,4,7,9\} \\
37 & \{1,4,7,9\} \\
38 & \{1,4,7,9,19\} \\
41 & \{1,4,9,11,21\}, \{1,4,9,11,21,40\} \\
42 & \{1,4,7,9,28,41\}, \{1,4,9,11,21,40\} \\
43 & \{1,4,9,11,21,40\} \\
44 & \{1,4,9,11,21,41\} \\
45 & \{1,4,9,11,21,44\} \\
46 & \{1,4,7,9,26\}, \{1,4,7,9,26,41\}, \{1,4,7,9,26,45\}, \{1,4,9,11,21,44\}, \{1,4,9,11,21,45\}, \{1,4,9,11,21,44,45\} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{The largest sizes.} At $N = 46$ and 47 the search ends with open candidates, which were settled afterwards on a machine with more memory. At $N = 46$ the last three unresolved candidates were $\{1,4,7,9,26\}$, $\{1,4,7,9,26,41\}$ and $\{1,4,7,9,26,45\}$. Exact computation gave 394 for each, bringing the number of optimal sequences to seven. At $N = 47$ the search was run with the trial value 407 and ends with 27 open candidates. The exact worst case of $\{1,4,7,9,26,46\}$ is 405, and for each of the other 26 an input costing at least 407 is stored (file \texttt{worst\_case/results/strong.json} of \cite{repo}). By Proposition \ref{prop:correct}, $\Wopt(47) = 405$, attained by this sequence only.

\paragraph{Structure.} For $N \le 15$ the optimal sequences have two or three gaps above 1, one or two of them close to $N$, and there are often many optimal sequences. For $16 \le N \le 37$ the sequence $\{1, 4, 7, 9\}$, alone or with one or two pair passes, is optimal at 19 of the 22 sizes. After the passes with gaps 9, 7 and 4, only pairs at distances 1, 2, 3, 5, 6 and 10 can still be out of order, so the final pass is cheap. As $N$ grows the 9-pass and 7-pass become expensive: without further gaps, $\{1,4,7,9\}$ has worst case 262 at $N = 35$ and 393 at $N = 45$, against 265 and 382 for $\{1,4,9,11\}$. For $38 \le N \le 47$ the optimal sequences are built sometimes on $1, 4, 9, 11$, usually continued by 21, sometimes on $1, 4, 7, 9$ with one more gap of 19, 26 or 28, and at four sizes on both. Neither prevails within this range: the first is alone at $43 \le N \le 45$, the second at $N = 47$.

The gaps interact strongly. At $N = 36$, where $\{1,4,7,9,19,34\}$ is optimal with 275 comparisons, replacing 19 by 18 or 20 gives 285 or 288, while removing it gives 278. A search that changes one gap at a time is therefore unreliable, and both the exhaustive search and the heuristic search below compare only complete sequences.

\FloatBarrier
\section{Best-found sequences for $64 \le N \le 512$}\label{sec:large}

\subsection{Method}\label{sec:largemethod}

At $N = 64$ the exact computation of Section \ref{sec:one} would need $10^{13}$ to $10^{17}$ states for a single good sequence, and the family elimination of Section \ref{sec:search} also loses its force, because families made of small gaps are hard to eliminate. For $N \ge 64$ we therefore have neither $\W(G)$ nor a proof of optimality. The search has two layers, both heuristic.

\emph{Lower bounds on $\W(G)$.} For a given sequence we look for expensive inputs by simulated annealing over permutations, with restarts of varying length. By Lemma \ref{lem:path}, exchanging two values changes only the costs charged to the values between them, so a move can be evaluated without re-sorting the whole array. Every value reported is the cost of a stored input, checked by plain simulation. It is a lower bound on $\W(G)$, and the true worst case may be higher.

\emph{Candidate sequences.} As in the search for average-case sequences \cite{ciura,avgpaper}, we rely on the observation that beginnings of sequences that are good for one $N$ remain good for larger $N$. Candidates at each size are complete sequences that share a beginning with the best sequences of the previous size and have new larger gaps, chosen jointly; whole families such as $\{1,4,9,\cdot,\cdot,\cdot\}$, $\{1,4,7,9,\cdot,\cdot\}$ and $\{1,4,10,\cdot,\cdot,\cdot\}$ were also screened. For $N \ge 91$ only gaps up to $N/2$ were considered: larger gaps improve the worst case only slightly, and they do not carry over to larger sizes. Between 16\,000 and 86\,000 sequences were screened at each size with short annealing runs, the worst being discarded after each round, and the survivors were attacked in further rounds with increasing effort.

Comparing sequences by lower bounds has a pitfall: the sequence with the lowest bound may simply be the one whose bad inputs are hardest to find. Several apparent winners were later pushed above their rivals by a longer or differently tuned attack. Sequences were therefore compared only under equal effort, and the final candidates at each size received several billion annealing moves per thread on 24 threads.

\subsection{Results}\label{sec:largeresults}

\begin{table}[!ht]
\centering
\caption{Best sequences found for $N \ge 64$. The worst-case values are lower bounds, each attained by a stored input. For $N \ge 91$ only gaps up to $N/2$ were searched.}\label{tab:large}
\begin{tabular}{@{}r l r r@{}}
\toprule
$N$ & Best-found sequence & Worst case & Average \\
\midrule
64 & 1, 4, 9, 11, 21, 60 & $\ge 631$ & 433.73 \\
91 & 1, 4, 9, 11, 30, 44 & $\ge 1045$ & 692.85 \\
128 & 1, 4, 9, 11, 30, 36, 59 & $\ge 1661$ & 1121.50 \\
181 & 1, 4, 9, 11, 30, 47, 59, 86 & $\ge 2646$ & 1782.54 \\
256 & 1, 4, 9, 11, 30, 47, 67, 95 & $\ge 4171$ & 2734.30 \\
362 & 1, 4, 9, 11, 30, 36, 70, 109, 171 & $\ge 6521$ & 4238.41 \\
512 & 1, 4, 9, 11, 30, 36, 59, 98, 162, 213 & $\ge 10119$ & 6654.86 \\
\bottomrule
\end{tabular}
\end{table}

Table \ref{tab:large} gives, for each size, the sequence with the lowest bound after the longest attack. At $N = 64$ three other sequences, with 57, 59 or 62 in place of 60, also stand at 631; the one listed has the lowest average. At $N = 91$ and 128 the listed sequence was the only one not pushed above its value by attacks that pushed every rival higher; the nearest rivals stand at 1047 and 1667. At $N \ge 256$ the bounds were still rising slowly when the attacks ended, so the true worst cases there are probably somewhat higher, and the ranking of close rivals could change.

The beginnings are stable. All seven sequences begin $1, 4, 9, 11$, one of the two beginnings found among the optimal sequences for $38 \le N \le 47$. The fifth gap is 21 up to $N = 64$ and 30 from $N = 91$ on, and the sixth is 36 or 47. No other beginning of four gaps competed: the closest, $\{1, 4, 9, 15\}$ continued by 31 or 35, was behind by 7 to 113 comparisons at $N \ge 128$.

These sequences look quite different from those that are good on the average. Their gaps do not grow by a roughly constant ratio near 2.2 but come in close pairs, such as 9, 11 and 30, 36, and there are more of them: ten gaps at $N = 512$, against seven in the best average-case sequence. The bounds grow faster than $N \log N$: the ratio of the worst case to $N \log_2 N$ is 1.55 at $N = 47$, 1.85 at $N = 128$ and 2.20 at $N = 512$.

\subsection{Worst case versus average case}\label{sec:tradeoff}

Table \ref{tab:tradeoff} gives the worst case of the sequences that minimize the average number of comparisons. These are taken from \cite{avgpaper} and, for the sizes not listed there, from the tables of \cite{repo}. The two goals conflict. For $26 \le N \le 47$ the average-optimal sequence needs 18\% to 27\% more comparisons in the worst case than the worst-case-optimal one, except at $N = 45$ (14\%), and the difference is of the same size for $N \ge 64$, where it is measured between lower bounds found with equal effort. In the other direction the price is lower: the sequences of Tables \ref{tab:exact} and \ref{tab:large} need 6\% to 16\% more comparisons on the average than the average-optimal ones for $N \ge 16$.

\begin{table}[!ht]
\centering
\caption{Worst case of the best sequences for the average case \cite{avgpaper,repo}, compared with the best worst case of Tables \ref{tab:exact} and \ref{tab:large}. Values for $N \le 47$ are exact; those for $N \ge 64$ are lower bounds.}\label{tab:tradeoff}
\begin{tabular}{@{}r l r r r@{}}
\toprule
$N$ & Best sequence for the average & Its worst case & Best worst case & Excess \\
\midrule
16 & 1, 5, 14 & 85 & 78 & 9.0\% \\
23 & 1, 4, 14 & 162 & 139 & 16.5\% \\
32 & 1, 4, 13 & 272 & 229 & 18.8\% \\
43 & 1, 4, 13, 37 & 451 & 356 & 26.7\% \\
45 & 1, 4, 9, 33 & 433 & 380 & 13.9\% \\
47 & 1, 4, 13, 41 & 511 & 405 & 26.2\% \\
64 & 1, 4, 9, 38, 62 & $\ge 723$ & $\ge 631$ & $\approx 15\%$ \\
91 & 1, 4, 9, 33, 86 & $\ge 1244$ & $\ge 1045$ & $\approx 19\%$ \\
128 & 1, 4, 9, 24, 85 & $\ge 2017$ & $\ge 1661$ & $\approx 21\%$ \\
181 & 1, 4, 10, 21, 70, 176 & $\ge 3390$ & $\ge 2646$ & $\approx 28\%$ \\
256 & 1, 4, 10, 27, 89, 238 & $\ge 5532$ & $\ge 4171$ & $\approx 33\%$ \\
362 & 1, 4, 10, 23, 67, 236, 355 & $\ge 8335$ & $\ge 6521$ & $\approx 28\%$ \\
512 & 1, 4, 10, 23, 57, 189, 483 & $\ge 12973$ & $\ge 10119$ & $\approx 28\%$ \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\section{Conclusion}\label{sec:conclusion}

The gap sequences that minimize the worst-case number of comparisons of Shellsort are now known for all $N \le 47$, against $N \le 16$ before. The step that makes this possible is the elimination of whole families of sequences by one input with only short inversions; the exact worst case then has to be computed for very few sequences. The optimal sequences are built on 1, 4, 7, 9 for most sizes from 16 to 37 and on either 1, 4, 7, 9 or 1, 4, 9, 11 from 38 to 47. The best sequences found by heuristic search up to $N = 512$ all begin 1, 4, 9, 11, continued by 30 from $N = 91$ on.

The limits are clear. The exact results depend on programs that are not formally verified, although the part for $17 \le N \le 23$ has been confirmed independently. For $N \ge 64$ the worst-case values are lower bounds and the sequences are only the best found: a better sequence may exist, and for close rivals the order may be wrong. Extending the exact results much further would need a stronger way to eliminate families of small gaps and a more compact exact computation. Whether the beginning 1, 4, 9, 11, 30 persists for larger arrays, whether the gaps follow any rule, and how the optimal worst case grows with $N$ are open questions.

\section*{Acknowledgments}

I thank the GitHub user Kazeshima for the independent verification of the results for 17 to 23 elements.

\emph{Use of AI tools.} The programs for the exhaustive search and for the searches at $N \ge 64$ were written and run with an AI assistant (Claude, Anthropic) under the author's direction, and the assistant also helped draft the text. The author reviewed all content and is responsible for it.

\appendix
\makeatletter\renewcommand{\@seccntformat}[1]{\ifnum\pdfstrcmp{#1}{section}=0 Appendix~\fi\csname the#1\endcsname\quad}\makeatother
\section{Pair passes: statements and proofs}\label{sec:appendix}

Throughout, $H$ is the set of gaps $h \ge N/2$ of $G$, whose passes come first; $\ell$ is the largest gap of $G \setminus H$, with chains of lengths $m_1, \dots, m_\ell$; and $G'' = G \setminus (H \cup \{\ell\})$. Let $\Lambda$ be the set of arrays $y$ with $y[i] < y[i+h]$ for all $h \in H$ and $0 \le i < N - h$.

\begin{lemma}\label{lem:pairs}
$\displaystyle \W(G) = \sum_{h \in H} (N - h) + \max_{\pi \in \Lambda} \mathrm{cost}_{G \setminus H}(\pi)$.
\end{lemma}

\begin{proof}
A chain of a gap $h \in H$ has at most two elements, and the second element of a two-element chain costs exactly one comparison, so the pass costs $N - h$ on every input. After it the array is $h$-sorted, and an $h$-sorted array remains $h$-sorted under later passes \cite[Section 5.2.1, Theorem K]{knuth}. So the array reaching the $\ell$-pass is in $\Lambda$. Conversely, on an input $\pi \in \Lambda$ the passes of $H$ change nothing.
\end{proof}

\paragraph{The dynamic program.} For $\pi \in \Lambda$ let $\sigma$ be the array after the $\ell$-pass, so that $\mathrm{cost}_{G \setminus H}(\pi)$ is the cost of the $\ell$-pass on $\pi$ plus $\mathrm{cost}_{G''}(\sigma)$. Place the values into $\pi$ in increasing order, and consider the moment when a value $v$ is placed at a position $x$ of $\ell$-chain $r$. Let $t$ be the number of positions of the chain before $x$, $a$ the number of those already filled, and $s$ the number of filled positions in the whole chain. In the $\ell$-pass $v$ costs $t - a + [a > 0]$. In $\sigma$ it stands at position $r + s\ell$, and the positions of $\sigma$ holding smaller values are the first positions of each chain, as many as that chain has filled positions in $\pi$; by Lemma \ref{lem:path} this determines the cost of $v$ in the passes of $G''$. Both costs depend only on $x$ and on the set of filled positions. That set is closed under the constraints: if it contains $i + h$ it contains $i$. So the maximum in Lemma \ref{lem:pairs} is the weight of a heaviest path through such sets.

\begin{lemma}\label{lem:swap}
Let $c_0, \dots, c_{m-1}$ be distinct, and let $i < j$ with $c_i < c_j$. Exchanging $c_i$ and $c_j$ does not decrease the number of comparisons made by straight insertion.
\end{lemma}

\begin{proof}
By (\ref{eq:cost}) the number of comparisons is $I + m - M$, where $I$ is the number of inversions and $M$ the number of elements smaller than all elements before them. Let $k$ be the number of elements between positions $i$ and $j$ with a value between $c_i$ and $c_j$. The exchange increases $I$ by $2k + 1$. It does not affect whether an element before $i$ or after $j$ counts towards $M$. An element between them can be newly counted only if its value lies between $c_i$ and $c_j$, which gives at most $k$. At position $j$, the element $c_j$ was not counted before, and $c_i$ is counted there afterwards only if it was counted at position $i$ before; so positions $i$ and $j$ together gain at most one. Hence $M$ increases by at most $k + 1 \le 2k + 1$.
\end{proof}

Call a position \emph{free} if it occurs in none of the constraints defining $\Lambda$.

\begin{lemma}\label{lem:backfill}
The maximum in Lemma \ref{lem:pairs} is attained by some $\pi \in \Lambda$ in which, within each $\ell$-chain, the values at the free positions decrease from front to back.
\end{lemma}

\begin{proof}
Let $x < y$ be free positions of the same $\ell$-chain with $\pi[x] < \pi[y]$, and exchange the two values. The result is still in $\Lambda$. Each chain holds the same values as before, so $\sigma$ and $\mathrm{cost}_{G''}(\sigma)$ are unchanged, and by Lemma \ref{lem:swap} the cost of the $\ell$-pass does not decrease. Each exchange increases the number of inversions of $\pi$, so after finitely many exchanges no such pair remains.
\end{proof}

The dynamic program may therefore fill the free positions of each chain from the last to the first. A state then consists of the set of filled positions among those that occur in constraints, and the number of filled free positions in each chain.

\paragraph{Front pair rules.} Suppose that for every $h \in H$ and $0 \le x < N - h$, the position $x$ is the first of its $\ell$-chain, $x + h$ is the last of its $\ell$-chain, the two chains are different, and no chain contains both a position $x$ and a position $x' + h'$ of this kind. For a chain $B$ whose last position is some $x + h$, call the chains of the corresponding positions $x$ its \emph{partners}. Given an $\ell$-sorted array $\sigma$, let $\mu_B$ be the largest of the smallest values of the partners of $B$, and $n_B$ the number of values of $B$ below $\mu_B$. Call $\sigma$ \emph{feasible} if $n_B < m_B$ for every such $B$.

\begin{lemma}\label{lem:rules}
Under these assumptions,
\[ \W(G) = \sum_{h \in H} (N - h) + \sum_r \binom{m_r}{2} + \max_{\sigma\ \mathrm{feasible}} \Bigl( \mathrm{cost}_{G''}(\sigma) - \sum_B \max(0,\, n_B - 1) \Bigr). \]
\end{lemma}

\begin{proof}
By Lemma \ref{lem:pairs} we must maximize the cost of the $\ell$-pass on $\pi$ plus $\mathrm{cost}_{G''}(\sigma)$ over $\pi \in \Lambda$. Fix $\sigma$, that is, the set of values in each chain, and maximize the cost of the $\ell$-pass over the arrangements of the values within the chains. By (\ref{eq:cost}) the element at index $t$ of a chain costs at most $t$, so a chain of $m$ elements costs at most $\binom{m}{2}$.

A chain whose first position occurs in a constraint attains $\binom{m}{2}$ with its smallest value first and the others in decreasing order, since each later element is then preceded by exactly one smaller element. This arrangement also puts the smallest possible value at the first position, which makes the constraints on its partners weakest. A chain that occurs in no constraint attains $\binom{m}{2}$ in decreasing order.

For a chain $B$ whose last position occurs in constraints, the constraints then say that its last value exceeds $\mu_B$, and no arrangement of the partners allows more. If the last value is the $j$-th smallest of $B$, it costs $(m_B - 1) - (j - 1) + [j > 1]$, and the other elements cost at most $\binom{m_B - 1}{2}$, attained in decreasing order. The total is $\binom{m_B}{2} - \max(0, j - 2)$. The smallest admissible $j$ is $n_B + 1$, and it exists if and only if $n_B < m_B$. The chains can be arranged independently, which gives the formula.
\end{proof}

When the values are placed into $\sigma$ in increasing order, $n_B$ is the number of values placed in $B$ before every partner of $B$ has received its first value. So the term $\max(0, n_B - 1)$ is accounted for by subtracting one comparison whenever the second or a later value of $B$ is placed at such a time, and by forbidding the last value of $B$ to be placed then. The states are those of Lemma \ref{lem:first} for $G \setminus H$.

\end{document}